\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,upquote,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathcal N}
\newcommand{\td}{\operatorname{trdeg}}
\newcommand{\acl}{\operatorname{acl}}
\newcommand{\spn}{\operatorname{span}_{\Q}}
\newcommand{\G}{\mathbb G}

\title{The number of unknowns in nested exponential equations}
\author{Christopher D. Long\\[3pt]\small\href{https://orcid.org/0009-0002-7614-381X}{ORCID 0009-0002-7614-381X}}
\date{January 2, 2027}
\begin{document}
\maketitle
\begin{abstract}
Let \(\N_k\) be the field obtained from algebraic numbers by algebraic closure and successive isolated complex solutions of exponential-polynomial systems in at most \(k\) unknowns. Exponential nesting is unrestricted. Assuming complex Schanuel, every inclusion \(\N_{k-1}\subset\N_k\), \(k\ge2\), has infinite transcendence degree. The same holds for isolated real solutions over real coefficients. The proof bounds predimension at every prefix of an evaluation and constructs polynomial graphs with maximal dimension under all rational projections. Independently of Schanuel, the graphs are perfectly rotund, have real exponential points, and require exactly \(k\) generators in the sense extending Kirby's depth-one condition. This gives explicit rational examples for Kirby's Question~(5) in Section~10 of his 2013 paper.
\end{abstract}

\section{The two assertions}
An exponential polynomial over \(E\subseteq\C\) is a finite expression in constants from \(E\) and variables, using addition, subtraction, multiplication and the complex exponential. At a step with current algebraically closed field \(E\), choose any finite system over \(E\) in at most \(k\) complex unknowns and any \emph{isolated complex} common zero. Adjoin its coordinates and take algebraic closure inside \(\C\). Start at \(\overline{\Q}\). The union \(\N_k\) over finite sequences is a field by concatenation. It allows singular isolated points, arbitrarily many equations, arbitrary finite nesting within a solve, and reuse of earlier solutions as coefficients. For \(k\ge1\) it contains exponentials of its elements by solving \(X-\exp(c)=0\). We can therefore retain all intermediate values of a completed evaluation. The theorem also applies to isolated complex solves of expressions with divisions by quantities nonzero at the chosen point, as explained below.

\begin{theorem}\label{main}
Assume complex Schanuel. For each \(k\ge2\) there are explicit systems of \(k\) exponential-polynomial equations in \(k\) unknowns, of nesting depth at most two, with nonsingular positive real solutions whose coordinates, over a countably infinite family of systems, are jointly algebraically independent over \(\N_{k-1}\). Consequently
\[
 \td_{\N_{k-1}}\N_k=\aleph_0 .
\]
\end{theorem}

A linear cycle of equations \(e^{x_i}=p_i+x_{i+1}\) cannot serve this purpose. Substitution gives one nested equation in \(x_1\). Our construction instead uses \(2k\) argument coordinates, half recoverable by direct substitution, with every \(k\)-dimensional rational projection of the graph still of dimension \(2k\).

We also address a question about abstract exponential fields. We use Kirby's terminology \cite[Sections 5, 8 and 10]{Kirby}. An E-field is a field of characteristic zero with a homomorphism from its additive group to its multiplicative group. An ELA-field is an algebraically closed exponential field of characteristic zero with surjective exponential map. In a strong extension \(F\triangleleft F|V\) associated to a perfectly rotund variety, write \(a\) for the designated generating tuple of \cite[Definition 3.10 and the paragraph following it]{Kirby}, so \((a,\exp a)\) is generic on \(V\) over \(F\). Write \(\langle F,c\rangle_E\) for the smallest exponential subfield containing \(F\) and a tuple \(c\), using field operations and exponentiation. The least length of \(c\) for which all coordinates of \(a\) lie in \(\langle F,c\rangle_E\) measures generation as in Kirby's depth-one condition. This count is distinct from syntactic nesting depth.

\begin{theorem}\label{kir}
Without assuming Schanuel, for every \(k\ge2\) there is a perfectly rotund variety \(V\) over \(\Q\) in \((\G_a\times\G_m)^{2k}\) with a positive real exponential point. In any associated strong extension the least length above is exactly \(k\). In particular \(V\) is not of depth one.
\end{theorem}

\paragraph{What was already known.}
The existence question in \cite[Section 10, Question (5)]{Kirby} asks for a perfectly rotund variety of depth different from one containing a complex exponential point. The bare affirmative answer already follows by combining results in the literature. In the proof of Proposition 7.5 Kirby takes the intersection of three generic affine hyperplanes in \((\G_a\times\G_m)^3\). He gives perfect rotundity and dominant additive projection there and identifies the example as not of depth one on p.~974. Take algebraically independent coefficients in \(\C\). In particular the coefficient matrix of the three multiplicative coordinates is invertible, so the example is a graph on an open set. Brownawell and Masser's existence theorem \cite[Proposition 2]{BM}, in the form stated and reproved in \cite[Theorem 1.5 and Section 5, arXiv version]{AKM}, supplies a complex exponential point. We give a separate verification of the depth obstruction below. Our contribution to this question is an explicit family over \(\Q\) with positive real points and a sharp generator count at every \(k\). We do not address existence for all perfectly rotund varieties.

For closed forms and inversions see Chow \cite{Chow} and Wang \cite{Wang}. D'Aquino, Fornasiero and Terzo \cite{DFT} study generic solutions with iterated exponentials. Here we ask about independence over the field of \emph{all} successive smaller solves.
Under Schanuel's conjecture we proved in \cite[Theorem 1]{Long} that the two-unit welfare constant is transcendental over a tower of one-variable equations with exponentials of rationally independent scalar multiples of the unknown. The companion manuscript \cite{Towers} allows arguments algebraic over the inputs and the coefficient field. Here even that restriction disappears. We keep track of predimension during evaluation. Theorem~\ref{main} does not decide whether the specific welfare constant belongs to \(\N_1\).

\section{Evaluation prefixes}
For a finite-dimensional rational subspace \(U\subset\C\) set
\[
 K_U=\acl(\Q(U,\exp U)),\qquad \delta(U)=\td_{\Q}K_U-\dim_{\Q}U.
\]
All closures are field-theoretic. The complex Schanuel hypothesis (SC) used in Theorem~\ref{main} is \(\delta(U)\ge0\) for all such \(U\), as in \cite{OpenAI}. Call \(U\) tight if equality holds. A rational basis and its exponentials suffice up to algebraic closure. Submodularity \cite[Lemma 7.1]{Kirby} gives
\begin{equation}\label{sub}
 \delta(A\cap B)+\delta(A+B)\le\delta(A)+\delta(B)
\end{equation}
since the graph field of a sum is the algebraic closure of the compositum, and \(K_{A\cap B}\subseteq K_A\cap K_B\). Under SC, sums and intersections of tight spaces are tight.

The same formulas hold over an exponential subfield \(F\) of a larger exponential field, for rational spaces modulo \(F\). In that setting use representatives of a basis, transcendence degree over \(F\), and dimension modulo \(F\). Changing representatives only introduces constants and exponential values from \(F\). Strongness of the extension means exactly the nonnegativity of this relative predimension on all finite spaces. Thus the relative arguments below need no conjecture.

\begin{lemma}\label{prefix}
Suppose \(U\) is tight. Evaluate expressions using \(h\) inputs and coefficients in \(K_U\). List the exponential arguments in order of evaluation, inner expressions first. For each prefix let \(P\) be the rational span of \(U\) and the arguments so far. Then \(\delta(P)\le h\). The same statement holds over a strong base \(F\) with \(U=0\) modulo \(F\).
\end{lemma}
\begin{proof}
Keep an argument only when it increases rational rank modulo \(U\) and preceding entries. A discarded argument has exponential algebraic over the previous graph field, by clearing rational denominators. Each retained argument is algebraic over the old field, inputs and earlier retained exponential values. At a prefix with \(r\) retained entries the relative transcendence degree over \(K_U\) is therefore at most \(h+r\). Subtract \(r\). This reasoning also permits field operations and algebraic choices between evaluations.
\end{proof}

\begin{lemma}\label{finish}
Assume SC. Every finite tower with bound \(h\) is contained in \(K_V\) for a tight \(V\) reached from zero by a flag with dimension increments one and \(\delta\le h\) throughout.
\end{lemma}
\begin{proof}
Suppose we start a solve over a subfield of \(K_U\) for tight \(U\), with chosen solution \(w\) of length at most \(h\). List all evaluated arguments \(b\) as in Lemma~\ref{prefix}, and set \(V=U+\spn b\). Choose a subtuple \(t\) giving a basis of \(V/U\), of size \(r\), and write \(b=u+Bt\) with each \(u_i\in U\) and \(B\) rational. Set \(t=Nv\) for a positive integer \(N\) clearing denominators in \(B\).

Temporarily use independent variables \(W,Z,Y\) for \(w,v,\exp v\). Replace each exponential gate by the corresponding Laurent monomial in \(Y\) times \(\exp(u_i)\). Impose the polynomial identities equating its input expression to \(u_i+(NBZ)_i\), and the original output equations. These identities are imposed at the chosen point, without assuming that its accidental rational relations hold for nearby inputs. Denominators can be cleared on the open neighbourhood where they are nonzero.

The algebraic locus of \((w,v,\exp v)\) over \(K_U\) satisfies those equations. Intersect it with the \(r\) analytic equations \(Y_j=\exp Z_j\). The intersection is locally isolated. Indeed induction over the gates reconstructs the original evaluation at \(W\), forcing \(W=w\) locally, and the selected subtuple then forces \(Z=v\). The locus is geometrically irreducible since \(K_U\) is algebraically closed. The chosen point is smooth on this locus, since it is generic over \(K_U\) in characteristic zero. Take local analytic coordinates centred there, as many as the transcendence degree of the tuple. By local isolation and R\"uckert's Nullstellensatz \cite[Corollary 3.9, author version]{AS}, a power of each coordinate lies in the ideal of the \(r\) graph equations. This remains true in the formal power series ring in these coordinates. Its dimension is their number, hence at most \(r\) by \cite[Proposition 10.60.9]{Stacks}. Hence
\[
 r\le\td_{K_U}K_V\le\td_{K_U}K_U(w,v,\exp v)\le r.
\]
Here SC gives the first inequality and \(K_V=\acl(K_U(v,\exp v))\). Thus \(V\) is tight and \(w\subset K_V\), including when \(r=0\). Concatenate the prefix flags, deleting repetitions. Algebraic closure at each stage remains inside the endpoint field.
\end{proof}

\begin{proposition}\label{barrier}
Suppose predimension is nonnegative, absolutely or relative to a strong base. Let \(H\) be tight of dimension \(2k\), with
\begin{equation}\label{profile}
 \delta(B)=\min(\dim B,2k-\dim B)\qquad(B\subseteq H).
\end{equation}
If a tight space \(V\) is reached by a flag from zero with unit increments and predimension at most \(k-1\), then \(H\cap V=0\). In the absolute case \(\td_{K_V}K_V K_H=2k\).
\end{proposition}
\begin{proof}
The intersection \(H\cap V\) is tight, so it is zero or \(H\). For every prefix space \(P\), inequality \eqref{sub} gives \(\delta(H\cap P)\le\delta(P)\). Intersection dimensions increase by at most one. To reach \(H\) they would have to pass through dimension \(k\), contradicting \eqref{profile}. Finally \(H+V\) is tight of dimension \(2k+\dim V\), giving the field assertion.
\end{proof}

\section{Polynomial graphs with maximal projections}
Fix \(k\ge2\) and \(n=2k\). For \(1\le i\le n\) put
\[
 s_i=\begin{cases}k+i&i\le k,\\i-k&i>k,\end{cases}
 \qquad
 S_i=\begin{cases}\{1,\ldots,k\}\cup\{s_i\}&i\le k,\\
 \{1,\ldots,n\}&i>k.\end{cases}
\]
Choose distinct primes \(p_i\ge5\), put \(P=\max p_i\), and set
\[
 d_{ib}=3\cdot 2^{2i-2+b}\quad(b=0,1),\qquad D=d_{n1},\qquad
 \epsilon=(4nD)^{-1}.
\]
Define
\begin{equation}\label{poly}
 F_i(X)=p_i+X_{s_i}
  +\epsilon\sum_{j\in S_i\setminus\{s_i\}}\sum_{b=0}^1(X_j/P)^{d_{ib}} .
\end{equation}
Let \(V\) be the graph \(Y_i=F_i(X)\) on the open set where all \(F_i\ne0\). For an integer matrix \(M\), write \(M\cdot V\) for the image under \((X,Y)\mapsto(MX,Y^M)\), with one monomial per row.

\begin{lemma}\label{rank}
For every matrix \(M\) of rank \(r\),
\[
 \dim(M\cdot V)=\min(2r,n).
\]
\end{lemma}
\begin{proof}
It suffices to prove the result for a \(k\times n\) matrix of rank \(k\). For smaller independent row sets extend to \(k\) rows, and for larger ones take a \(k\)-row subset. Rationally dependent rows add no dimension since their monomials are algebraic over the independent ones. In characteristic zero, ordinary differentiation of the additive rows and logarithmic differentiation of the monomials reduce the assertion to
\begin{equation}\label{test}
 \det\begin{pmatrix}M\\ MJ\end{pmatrix}\ne0,\qquad
 J_{ij}=\frac{\partial F_i/\partial X_j}{F_i}
 \quad\text{in }\Q(X).
\end{equation}

First replace each power term \(\epsilon(X_j/P)^{d_{ib}}\) by its own indeterminate \(T_{ijb}\), using \(d_{ib}T_{ijb}/X_j\) for its derivative. This is a formal substitution into the differentiated entries. Over \(\Q(X)\), row \(i\) of the formal \(J\) is dense in the coordinate row space on \(S_i\). Indeed its entry at \(s_i\) is the reciprocal of the formal denominator. Prescribe this entry arbitrarily nonzero, fixing the sum of the \(T\)'s in the row. For every other supported column the numerator prescribes a weighted sum of its two \(T\)'s. These constraints are independent since the two weights differ and at least one such column exists. Different rows have separate parameters.

Choose \(k\) column indices \(I\) with \(M_I\) invertible. There is a set \(L\) of \(k\) coordinate rows forming a basis modulo the row space of \(M\), for instance those complementary to \(I\). For every nonempty \(A\subseteq I\),
\[
 \left|\bigcup_{i\in A}S_i\right|\ge k+|A|,
 \qquad
 \left|L\cap\bigcup_{i\in A}S_i\right|\ge |A|.
\]
Here \(L\) is identified with its index set. Hall's theorem \cite{Hall} gives distinct representatives in \(L\). Set the rows indexed by \(I\) equal to these coordinate rows and the others to zero. Then \(MJ\) has rank \(k\) modulo the rows of \(M\). This specialization in the closure suffices by density.

Finally the actual powers cannot cancel the formal determinant. Expand the bottom block by Cauchy--Binet, or by multilinearity and alternation, to obtain a linear combination of minors of \(J\), each using each row and column at most once. Multiply by all formal row denominators and by \(\prod_j X_j\). The resulting nonzero polynomial has degree at most one in each \(T_{ijb}\). Its degree in each \(X_j\) is at most two. The column factor contributes at most one after clearing \(1/X_j\), and \(s_i=j\) for only one row. On substituting the powers, the exponent in column \(j\) is
\[
 a_j+3\sum_{i,b} e_{ijb}2^{2i-2+b},\qquad
 0\le a_j\le2,\quad e_{ijb}\in\{0,1\},
\]
with missing indices set to zero. Reduction modulo three and binary expansion recover the entire original monomial. The nonzero rational scaling factors do not affect injectivity. This proves \eqref{test}.
\end{proof}

\section{Perfect rotundity and generation}
\begin{lemma}\label{kummer}
The variety \(V\) is perfectly rotund in the sense of \cite[Definition 5.1]{Kirby}.
\end{lemma}
\begin{proof}
The graph is irreducible of dimension \(n\), with dominant additive projection, hence additively free. Lemma~\ref{rank} gives the strict dimension inequalities at every intermediate rank. Over any algebraically closed field of characteristic zero, each \(F_i\) is irreducible since it is monic linear in \(X_{s_i}\) with remaining terms independent of that variable. The polynomials are pairwise nonassociate by their distinct linear parts. The valuation at \(F_i\) of \(F_j\) is the Kronecker delta, giving multiplicative freeness.

For every positive integer \(m\), the same valuations show that the classes of the \(F_i\) generate a copy of \((\mathbb Z/m\mathbb Z)^n\) in the function field modulo \(m\)-th powers. By Kummer theory adjoining their \(m\)-th roots has degree \(m^n\). Equivalently the Galois group acts through a subgroup of \(\mu_m^n\), and a proper subgroup would be killed by a nontrivial character, giving a forbidden product relation modulo powers. The root cover over the open graph is finite free of rank \(m^n\) and embeds in its generic fibre, a field. It is irreducible. This holds at every level, and any finite set of coherent roots is controlled by a common multiple of their orders. This is Kummer genericity as required in \cite[Definitions 3.4 and 3.10]{Kirby}.
\end{proof}

\begin{lemma}\label{real}
The graph contains a real exponential point \((x,\exp x)\) with \(x\in(0,P)^n\), nonsingular for the equations \(\exp X_i=F_i(X)\).
\end{lemma}
\begin{proof}
On \([0,P]^n\) one has \(5\le F_i\le2P+1\) and the sum of absolute partial derivatives of \(F_i\) is at most \(1+2n\epsilon D/P=1+1/(2P)\). Hence the real map \(X\mapsto\log F(X)\) sends the cube into its interior and is a strict contraction in the maximum norm. The unique fixed point there has invertible \(I_n-J(x)\). Multiplying by \(\operatorname{diag}(F_i(x))\) gives the complex Jacobian of the equations. No uniqueness outside the cube is needed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{kir}]
By Lemmas~\ref{kummer} and \ref{real} only generation remains. For clarity, Kirby's construction \cite[Definition 3.10, Proposition 5.2 and Proposition 5.6]{Kirby} first takes the partial exponential extension given by a generic point of the graph and its coherent roots, then freely completes to an ELA-field. One may take a countable ELA-base, for example a countable elementary substructure of the complex exponential field. Kummer genericity fixes the coherent-root locus, and rotundity gives strongness. The lower bound works in \emph{every} strong extension with such a generic point, irrespective of choices of completion or base. Write \(a\) for the generic generating tuple and \(H\) for its rational span modulo \(F\). This has dimension \(n\) by additive freeness. Genericity and Lemma~\ref{rank} give \eqref{profile} for the relative predimension, since every rational subspace can be represented by integral rows after clearing denominators.

Suppose every \(a_i\) belongs to \(\langle F,c\rangle_E\) with \(c\) of length less than \(k\). Each coordinate is obtained by a finite computation using field operations and exponentiation. List the exponential arguments of these computations, then append the coordinates of \(a\) themselves as arguments. Every prefix \(P'\) has relative predimension at most \(k-1\) by Lemma~\ref{prefix}. The last space contains \(H\), so the intersections with \(H\) pass through dimension \(k\). Inequality \eqref{sub} and strongness give \(\delta(H\cap P')\le\delta(P')\), impossible at that dimension. This does not require the last space to be tight. In particular the putative generators need not belong to the rational span of \(a\), or even to its graph field.

Conversely the first \(k\) equations recover \(a_{k+i}\) from \(a_1,\ldots,a_k\) and their exponentials by subtraction, for \(1\le i\le k\). This proves the exact count. Taking \(k=2\) gives the asserted example for \cite[Section 10, Question (5)]{Kirby}. Relative nonnegativity here is part of strongness. We have not assumed that the real point from Lemma~\ref{real} is generic.
\end{proof}

\paragraph{Check on the earlier three-hyperplane example.}
Here is a proof of the depth assertion used in the historical comparison, independent of Theorem~\ref{kir}. Solve the three equations in \cite[proof of Proposition 7.5]{Kirby} as \(Y=b+AX\). The entries of \(A\) are algebraically independent over \(\Q\), since fixing the invertible coefficient matrix of \(Y\) leaves an invertible linear change of the nine generic coefficients of \(X\). For rationally independent integral rows \(m,l\), the three functions \(mX,lX,Y^m\) are algebraically independent. Indeed, along a nonzero rational vector \(v\) killed by both rows, the logarithmic derivative of the last function is
\[
 \sum_i m_i (Av)_i/Y_i .
\]
This is nonzero by the distinct linear factors \(Y_i\) and \((Av)_i\ne0\). A rational function algebraic over the field of the two linear forms would have zero derivative in this direction. Rank-one projections thus have dimension two and rank-two projections have dimension three. The same distinct-factor argument as in Lemma~\ref{kummer} gives freeness and Kummer genericity.

Let \(H\) be the relative span of this generic triple over the strong base. If it were generated as above from one element \(c\), take the prefix \(P'\) immediately before the intersection with \(H\) grows from a line \(B\) to a plane. Then
\(\delta(B)=1\le\delta(P')\le1\).
Write \(K\) for the relative graph field of \(P'\), taking algebraic closure in the ambient ELA-field. The estimate in Lemma~\ref{prefix} bounds even the degree of transcendence after adjoining \(c\) by \(\dim P'+1\). Thus \(c\in K\), and the next argument, being computed from \(c\) and previous values, lies in \(K\). Consequently \(K\) contains a second independent argument from \(H\) modulo the base. But \(\delta(H+P')=0\) by \eqref{sub}, so adjoining the triple to \(K\) increases transcendence degree by two. This is impossible since \(K\) already contains the two arguments and the exponential of the first, which have transcendence degree three by the preceding calculation. This proves the claim.

\section{Sharpness for complex towers}
\begin{proof}[Proof of Theorem~\ref{main}]
For \(1\le i\le k\) define
\[
 B_i(t)=e^{t_i}-p_i-\epsilon\sum_{j=1}^k\sum_{b=0}^1(t_j/P)^{d_{ib}}.
\]
The promised \(k\) equations are
\[
 \exp B_i(t)=F_{k+i}(t,B(t))\qquad(1\le i\le k).
\]
The first half of the original equations is precisely \(X_{k+i}=B_i(t)\). Thus the solution of Lemma~\ref{real} projects to an isolated solution of this system, nonsingular by elimination of the identity block up to sign in the first half of the original Jacobian. All \(2k\) coordinates belong to \(\N_k\).

Take countably many blocks with disjoint sets of primes. First consider any finite collection and write \(x\) for the concatenation of the chosen solutions. If its rational span has dimension \(r\), SC gives \(\td_\Q\Q(x)=r\), because all its exponentials are polynomials in \(x\), and the opposite inequality follows from linear relations. Thus \(x\) is generic on the rational linear subspace cut out by all its homogeneous rational relations. For any integral relation \(m\cdot x=0\), exponentiation and clearing denominators give
\[
 \prod_{m_i>0}F_i(x)^{m_i}=\prod_{m_i<0}F_i(x)^{-m_i}
\]
with indices understood blockwise. This polynomial identity holds throughout that subspace, in particular at the origin. Since \(F_i(0)=p_i\), prime factorization forces \(m=0\). All the coordinates are therefore algebraically independent over \(\Q\). Each block spans a tight space \(H_j\) satisfying \eqref{profile} by Lemma~\ref{rank}, and their sum is direct and tight.

Given finitely many coefficients from \(\N_{k-1}\), put them in a common finite tower. Lemma~\ref{finish} provides a flag \(P_i\) ending at \(V'\) with those coefficients in \(K_{V'}\). Write \(A\) for the sum of any preceding blocks, with \(A=0\) allowed. Both \(A\) and \(V'+A\) are tight. Along the flag \(P_i+A\) we have
\[
 \delta(P_i+A)\le\delta(P_i)-\delta(P_i\cap A)\le k-1.
\]
For the next block \(H_j\) the intersections with this flag start at zero, increase by at most one dimension, and end tight. As in Proposition~\ref{barrier}, they cannot reach dimension \(k\), so \(H_j\cap(V'+A)=0\). Tightness of sums gives an increase of \(2k\) in graph transcendence degree on adding this block. Its exponential coordinates are polynomials in its arguments. Induction therefore gives joint algebraic independence of all these arguments over \(K_{V'}\), proving the lower bound by finite character.

Finally every \(\N_k\) is countable. Over a countable field there are countably many systems and each has at most countably many isolated solutions by second countability. Iterate this observation through the finite stages, allowing algebraic closure. This proves the upper bound.
\end{proof}

\section{Isolated real solutions}
Let \(\N_k^{\mathbb R}\) be the analogous tower starting at the real algebraic numbers, taking relative algebraic closure in \(\mathbb R\), with real coefficients and isolated real zeros. The dimension argument in Lemma~\ref{finish} alone does not suffice here. A real isolated zero can belong to a complex curve.

\begin{proposition}\label{realcase}
Under SC, \(\N_k^{\mathbb R}\subseteq\N_k\). In particular Theorem~\ref{main} holds also for the real hierarchy.
\end{proposition}
\begin{proof}
Maintain a tight real argument space \(U\) with \(E=K_U\subseteq\N_k\) containing the preceding real tower field. Use the notation of Lemma~\ref{finish} for a real step, so \(w,v,\exp v\) are real and \(E\) is stable under conjugation. Put \(y=\exp v\), \(L=E(v,y)\), \(s=\td_E L\). We show that the \(r\) forms
\[
 \omega_i=dy_i/y_i-dv_i
\]
are independent in the space of field differentials \(\Omega_{L/E}\).

Let \(\Delta\) be their common annihilator in the \(E\)-derivations of \(L\) into itself, with dimension \(d\) over \(L\), and let \(C_0\) be the common constant field. If \(d=0\), independence follows from \(s\ge r\) and the fact that the forms span. Otherwise make a unimodular integral change of the arguments and the corresponding monomial change of the \(y_i\) so that the first \(r-q\) arguments lie in \(C_0\) and the remaining \(q\) are rationally independent modulo \(C_0\). This uses saturation of the integral relations modulo constants. The first \(r-q\) exponentials are also constants by the defining differential equations. SC together with tightness of \(U\) gives \(\td_E C_0\ge r-q\).

A basis of \(\Delta\) has derivative matrix of rank \(d\) on the remaining arguments, since the derivatives on \(v\) determine those on \(y\) and hence on all of \(L\). In particular \(q>0\). Ax's differential theorem \cite[Theorem 3]{Ax}, in the form of \cite[Theorem 5.1]{Kirby10}, gives \(\td_{C_0}L\ge q+d\). Thus \(s\ge r+d\), proving independence by duality. This use of the differential equations concerns only derivations in the annihilator.

The forms remain independent after adjoining \(w\), by separability. At \((w,v,y)\) the algebraic locus over \(E\) is smooth since the point is generic in characteristic zero. The independence just proved says that the analytic graph equations have rank \(r\) on its tangent space, since their differentials there are \(y_i\omega_i\). The locus is defined over the reals by conjugation invariance, taking real and imaginary parts of defining polynomials. The real implicit function theorem gives local real intersection dimension \(\td_E E(w,v,y)-r\). Real isolation forces this to be zero by the same reconstruction as in Lemma~\ref{finish}. The intersection is therefore also complex isolated by the complex implicit function theorem.

To keep the original number of unknowns, take finite defining equations for this algebraic locus. In them substitute \(Z=t(W)/N\) and \(Y=\exp Z\), where \(t(W)\) denotes the selected original input expressions of the exponential gates. The resulting equations over \(E\) have \(w\) as an isolated complex solution. Any nearby solution lifts to the isolated graph intersection. Only finitely many coefficients of \(E\) are needed. Thus \(w\) and its intermediate values belong to \(\N_k\), and the dimension equality makes the enlarged real argument space tight. This proves the induction. The positive witnesses of Theorem~\ref{main} already belong to the real tower of the larger bound and remain independent over the complex tower of the smaller bound.
\end{proof}

\paragraph{Scope.}
The lower bound allows unbounded finite nesting and arbitrarily many successive smaller solves. The prefix bound is necessary. Its sharpness on this family does not establish a general converse for arbitrary flags.

\section{An independent certificate in dimension four}
For the example answering Kirby's question one can bypass the formal substitution in Lemma~\ref{rank}. Take \(k=2\) and \(p=(5,7,11,13)\). The four coordinates of the point of Lemma~\ref{real} are approximately
\[
 (2.02376727447,\ 2.27482388960,\ 2.56677594013,\ 2.72620597567).
\]
For a two-element column set \(I\subset\{1,2,3,4\}\) put \(u_I=\det M_I\). Laplace expansion and Cauchy--Binet give
\[
 \det\begin{pmatrix}M\\MJ\end{pmatrix}
 =\sum_{I,H}(-1)^{3+\sum_{j\in I}j}u_Iu_H\det J_{H,I^c}.
\]
Use lexicographic order on the six sets and on their 21 unordered pairs with repetition, adding the two coefficients for distinct sets. Evaluate these 21 rational coefficient functions with
\(X=(t,t^5,t^{13},t^{29})\), for \(t=2,\ldots,22\), reducing modulo \(1\,000\,000\,007\). All denominators are units. The determinant with these evaluations as rows is
\[
 74\,113\,711\pmod {1\,000\,000\,007}.
\]
This small calculation is reproduced in \texttt{anc/plucker.py}. The evaluation matrix is thus invertible over \(\Q\). An identically zero projection determinant would force all \(u_Iu_H\) to vanish, including every square, contradicting rank two. This certificate works for all projections at once. No numerical approximation of the solution enters it.


\begin{thebibliography}{99}
\bibitem{AS} M. Aschenbrenner and A. Srhir, \href{https://doi.org/10.1002/mana.202200280}{Analytic Nullstellens\"atze and the model theory of valued fields}, Math. Nachr. \textbf{297} (2024), 2873--2917. \href{https://www.mat.univie.ac.at/~maschenbrenner/pdf/Analytic\%20Nullstellensatz.pdf}{Author version}.
\bibitem{AKM} V. Aslanyan, J. Kirby and V. Mantova, \href{https://doi.org/10.1093/imrn/rnab340}{A geometric approach to some systems of exponential equations}, Int. Math. Res. Not. IMRN (2023), 4046--4081. \href{https://arxiv.org/abs/2105.12679v2}{arXiv:2105.12679v2}.
\bibitem{Ax} J. Ax, \href{https://doi.org/10.2307/1970774}{On Schanuel's conjectures}, Ann. of Math. (2) \textbf{93} (1971), 252--268.
\bibitem{BM} W. D. Brownawell and D. W. Masser, \href{https://doi.org/10.1112/jlms.12014}{Zero estimates with moving targets}, J. Lond. Math. Soc. (2) \textbf{95} (2017), 441--454.
\bibitem{Chow} T. Y. Chow, \href{https://arxiv.org/abs/math/9805045}{What is a closed-form number?}, Amer. Math. Monthly \textbf{106} (1999), 440--448.
\bibitem{DFT} P. D'Aquino, A. Fornasiero and G. Terzo, \href{https://doi.org/10.1090/tran/7206}{Generic solutions of equations with iterated exponentials}, Trans. Amer. Math. Soc. \textbf{370} (2018), 1393--1407.
\bibitem{Hall} P. Hall, \href{https://doi.org/10.1112/jlms/s1-10.37.26}{On representatives of subsets}, J. London Math. Soc. \textbf{10} (1935), 26--30.
\bibitem{Kirby10} J. Kirby, \href{https://doi.org/10.1112/blms/bdq044}{Exponential algebraicity in exponential fields}, Bull. Lond. Math. Soc. \textbf{42} (2010), 879--890. \href{https://arxiv.org/abs/0810.4285}{arXiv:0810.4285}.
\bibitem{Kirby} J. Kirby, \href{https://doi.org/10.2140/ant.2013.7.943}{Finitely presented exponential fields}, Algebra Number Theory \textbf{7} (2013), 943--980.
\bibitem{Towers} C. D. Long, \emph{Algebraic independence over towers of exponential equations}, manuscript, 2027.
\bibitem{Long} C. D. Long, \emph{The two-unit welfare constant and iterated exponential equations under Schanuel's conjecture}, Hexagon submission 2701.01512v1, January 2, 2027.
\bibitem{OpenAI} OpenAI, \href{https://github.com/openai/math/tree/main/preprints/Schanuels-conjecture-December-11-2026}{Schanuel's conjecture}, preprint, December 11, 2026 edition.
\bibitem{Stacks} The Stacks Project Authors, \href{https://stacks.math.columbia.edu/tag/00KD}{The Stacks Project, Algebra, Dimension}, Tag 00KD.
\bibitem{Wang} M. Wang, \href{https://aixiv.online/pdf/2612.13819v1}{Elementary numbers, exponential equations and Lambert \(W\) under Schanuel's conjecture}, preprint 2612.13819v1, 2027.
\end{thebibliography}
\end{document}